\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,aliascnt}
\usepackage[a4paper,textwidth=153mm,textheight=233mm,centering]{geometry}
\usepackage{booktabs,graphicx,needspace,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=MidnightBlue,
 citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Hao Zheng's conjecture on the Hurwitz existence problem},
 pdfauthor={Yuliang Chen, Bingqian Li, Dun Liang, Yiqian Shi, Tianyang Sun, Yiru Wang, Zhiqiang Wei, Bin Xu, Yu Ye, Yi Zhou}}
\newcommand{\reserve}[1]{\AddToHook{env/#1/before}{\Needspace{5\baselineskip}}}
\newtheorem{theorem}{Theorem}[section]
\reserve{theorem}
\newcommand{\declarestatement}[2]{%
 \newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}\reserve{#1}}
\declarestatement{proposition}{Proposition}
\declarestatement{lemma}{Lemma}
\declarestatement{corollary}{Corollary}
\theoremstyle{definition}
\declarestatement{definition}{Definition}
\declarestatement{example}{Example}
\theoremstyle{remark}
\declarestatement{remark}{Remark}
\numberwithin{equation}{section}
\AddToHook{cmd/section/before}{\Needspace{9\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*}
\allowdisplaybreaks[1]
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\wt}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\mk}[1]{\underline{#1}}
\newcommand{\ind}{\mathbf{1}}
\DeclareMathOperator{\lcm}{lcm}

\title[Zheng's conjecture on the Hurwitz existence problem]
 {Hao Zheng's conjecture\\ on the Hurwitz existence problem}
\author[Y. Chen]{Yuliang Chen}
\author[B. Li]{Bingqian Li}
\author[D. Liang]{Dun Liang}
\author[Y. Shi]{Yiqian Shi}
\author[T. Sun]{Tianyang Sun}
\author[Y. Wang]{\\Yiru Wang}
\author[Z. Wei]{Zhiqiang Wei}
\author[B. Xu]{Bin Xu}
\author[Y. Ye]{Yu Ye}
\author[Y. Zhou]{Yi Zhou}

\address[Yuliang Chen]{School of the Gifted Young, University of Science
 and Technology of China, Hefei, Anhui 230026, China}
\address[Bingqian Li and Yi Zhou]{National Engineering Laboratory for
 Brain-inspired Intelligence Technology and Applications, School of Information
 Science and Technology, University of Science and Technology of China,
 Hefei, Anhui 230026, China}
\address[Dun Liang]{Hengyang Normal University, Hengyang, Hunan, China}
\address[Yiqian Shi, Tianyang Sun, Yiru Wang, Bin Xu, and Yu Ye]{School of
 Mathematical Sciences, University of Science and Technology of China,
 Hefei, Anhui 230026, China}
\curraddr[Yiru Wang]{Department of Statistics and Data Science,
 National University of Singapore, Singapore}
\address[Zhiqiang Wei]{School of Mathematics and Statistics, Henan University,
 Kaifeng, Henan 475004, China}
\subjclass[2020]{Primary 57M12, 14H30. Secondary 30F10, 20B25, 05C10}
\keywords{Hurwitz existence problem, branched covering of the sphere,
 monodromy, partitions, ramification, lifting}
\date{}
\begin{document}
\begin{abstract}
We prove Hao Zheng's conjecture on branched coverings of the sphere
by connected surfaces of genus at least two. In this range the
Riemann--Hurwitz formula suffices for realizability apart from the
three families of branch data specified by Zheng. All the exceptions
have at least four branch values. We reduce the existence assertion
to three branch values by replacing two permutations by their product
while keeping the degree fixed. For three branch values we write the
degree as \(p+s\), with \(p\) prime, and lift a marked auxiliary
cover of degree \(s\). The genus bound allows three attachments on an
auxiliary sphere, even when the prescribed partitions have common
divisors. In a boundary case of genus two we remove periods from
the partitions and restore them by gluing marked triangulations.
Finite verifications are included with the paper.
\end{abstract}
\maketitle

\begingroup
\noindent\textbf{Generative AI disclosure.}
In May 2026, OpenAI's \mbox{GPT-5.5 Pro} gave a proof that Hao Zheng's
conjecture reduces to the case of three branch values (\(k=3\)).
We studied the argument in depth and verified each step before writing
the version presented in \cref{sec:reduction}. In January 2027,
OpenAI's \mbox{GPT-6.3 Astra} gave a proof of the \(k=3\) case
(\cref{thm:main}). We also used \mbox{GPT-6.3 Astra} to organize the
argument and to draft and revise the manuscript. We, the human authors,
currently rate our understanding of the proof of Hao Zheng's conjecture
for \(k=3\) at \(0\%\). We have begun working through this proof in
detail and formally verifying it in Lean.\par
\endgroup

\section{Introduction}\label{sec:intro}

Which collections of partitions occur as the local degrees of a connected
branched covering of the sphere? The Riemann--Hurwitz formula determines
the genus of the covering surface, but even a nonnegative integral genus
need not suffice for existence. Hao Zheng conjectured that once the genus
is at least two, precisely three families of branch data are exceptional
\cite[Conjectures~5 and~15]{Zheng}. We prove this conjecture.

\begin{definition}\label{def:data}
Write \(P(d)\) for the set of partitions of \(d\).
For \(\lambda=[a_1,\ldots,a_r]\in P(d)\) put
\[
 \ell(\lambda)=r,\qquad v(\lambda)=\sum_{j=1}^r(a_j-1)=d-r .
\]
We call \(\lambda\) a \emph{row}, write \(\lambda(j)\) for the
multiplicity of \(j\), and use \(j^b\) inside a partition for \(b\)
parts of size \(j\). A row is nontrivial if it differs from \([1^d]\).
A branch datum \(\Lambda=\{\lambda_1,\ldots,\lambda_k\}\) is a collection
of nontrivial rows in \(P(d)\), with repetitions counted. Its total
branching is \(v(\Lambda)=\sum_{i=1}^k v(\lambda_i)\).
It is \emph{compatible} of genus \(g\) if
\begin{equation}\label{eq:RH}
                 v(\Lambda)=2(d+g-1),\qquad g\in\ZZ_{\ge0}.
\end{equation}
\end{definition}

Identify \(S^2\) with \(\PP^1_{\CC}\). We say that \(\Lambda\) is
\emph{realizable} if there is a holomorphic map
\(\varphi\colon M\to S^2\) of degree \(d\) from a compact connected
Riemann surface, with the given rows over \(k\) distinct prescribed
points and unramified elsewhere. A local map \(w\mapsto w^e\)
contributes the part \(e\), including \(e=1\). Thus \eqref{eq:RH}
is necessary and \(g\) is the genus of \(M\). Throughout the paper
the branch values may be chosen arbitrarily.

For even \(d\) write \(\delta_d=[2^{d/2}]\) for the type of a
fixed-point-free involution.

\begin{theorem}[Zheng's conjecture]\label{thm:full}
Let \(\Lambda=\{\lambda_1,\ldots,\lambda_k\}\) consist of nontrivial
partitions of \(d\ge2\). Suppose \(v(\Lambda)\) is even and
\(v(\Lambda)\ge 2d+2\). Then \(\Lambda\) is realizable if and only if,
up to ordering, it is not one of the following:
\begin{align*}
 E_1\quad &\{\underbrace{\delta_4,\ldots,\delta_4}_{k-1},[3,1]\}
       && d=4,\quad k\ge5,\\
 E_2\quad &\{\delta_{16},\delta_{16},\delta_{16},[3^5,1]\}
       && d=16,\quad k=4,\\
 E_3\quad &\{\delta_d,\delta_d,\delta_d,[5,3,2^{(d-8)/2}]\}
       && d\ge8\ \text{even},\quad k=4.
\end{align*}
\end{theorem}

Indeed \(g=k-3\) in \(E_1\), while both \(E_2\) and \(E_3\) have
genus two. Thus the theorem also gives the answer for a fixed source
genus \(g\ge2\) by imposing \eqref{eq:RH}. Since each row contributes
at most \(d-1\), the hypothesis forces \(k\ge3\).

\subsection{Three branch values}
For \(k=3\) write \(\ell_i=\ell(\lambda_i)\). Now \eqref{eq:RH} reads
\begin{equation}\label{eq:genus}
             g=\frac{d+2-\ell_1-\ell_2-\ell_3}{2}\in\ZZ_{\ge0}.
\end{equation}
The three exceptions all require more than three branch values.
The following statement is the part of \cref{thm:full} to which we
will reduce the existence problem.

\begin{theorem}[Three branch values]\label{thm:main}
Let \(\lambda_1,\lambda_2,\lambda_3\in P(d)\) satisfy
\eqref{eq:genus} with \(g\ge2\). There is a connected covering of
degree \(d\) and genus \(g\) with these rows over \(0,1,\infty\),
respectively, and unramified elsewhere.
\end{theorem}

For use with auxiliary covers we allow trivial rows at specified
points, counting all of their parts in \eqref{eq:genus}. Such a row
cannot occur in \cref{thm:main}, since \(\sum_i\ell_i\le d-2\).
The genus restriction matters. For example, \([2,2],[2,2],[3,1]\)
are compatible of genus zero. Two double transpositions in \(\Sigma_4\)
belong to the Klein four group, so their product cannot be a three-cycle.

\subsection{Monodromy and the two steps of the proof}
Write \(\Sigma_d\) for the symmetric group on \(\{1,\ldots,d\}\).
The notation \(\sigma\in\lambda\) means that \(\sigma\) has cycle
type \(\lambda\). We compose permutations with the rightmost factor
acting first. Realizability is equivalent to the existence of
\begin{equation}\label{eq:triple}
 \sigma_i\in\lambda_i,\qquad
 \sigma_1\cdots\sigma_k=1,\qquad
 \langle\sigma_1,\ldots,\sigma_k\rangle
 \ \text{transitive on }\{1,\ldots,d\}.
\end{equation}
Indeed, choose peripheral loops with product one about the prescribed
points, composing paths in the same order as permutations. Continuation
of the sheets gives the stated cycles. Removing finitely many points
leaves the source connected. Conversely, the punctured sphere has
these generators with the single product relation. The transitive
action gives a connected unramified cover. Pull back the complex
structure and fill each end by \(w\mapsto w^e\) for the corresponding
cycle length \(e\) \cite[Lemma~2.1]{EKS}. This also proves the assertion
about the choice of branch values. The change
\[
                  (\sigma,\tau)\longmapsto
                  (\tau,\tau^{-1}\sigma\tau)
\]
exchanges adjacent types while preserving the product and the generated
group. We may therefore order the rows as convenient.

In \cref{sec:reduction} we reduce \cref{thm:full} to \cref{thm:main}
without changing the degree. We replace two rows by the cycle type
of a product. When this preserves total branching, induction on \(k\)
usually applies. When it decreases the genus, we arrange that one
row of the new datum has length one or two. The results of Edmonds,
Kulkarni and Stong \cite{EKS} and of Baroni and Petronio \cite{BP}
then determine realizability. Tracking the exceptions to the length-two
criterion explains the role of the three equal rows in \(E_2,E_3\).

For three branch values the problem changes. A further compression
would leave only two values, for which a transitive product-one pair
must consist of a full cycle and its inverse. Instead we pass to
a smaller degree by the lifting theorem of Sun, Xu, Ye and Zhou
\cite[Theorem~2.1]{TC}. We describe the choices of marks in
\cref{sec:lifting}. A family in genus two is treated by a periodic
construction in \cref{sec:periods}. We then bound the shortest parts of
a possible counterexample in \cref{sec:prefix}. In even degree
\cref{sec:even} completes three initial segments of the rows.
In odd degree we use the covers of \cref{sec:systems} and the
multiplicity estimates of \cref{sec:odd}. We conclude in
\cref{sec:conclude}. \Cref{sec:verify} gives the finite checks.

\section{Reduction to three branch values}\label{sec:reduction}

\subsection{The three obstructions}
\begin{proposition}\label{prop:exceptions}
None of the data \(E_1,E_2,E_3\) in \cref{thm:full} is realizable.
\end{proposition}
\begin{proof}
For \(E_1\) the double transpositions lie in the Klein four group
and their product cannot be a three-cycle. In the other two cases
\eqref{eq:triple} would express a permutation of the last type as a
product of three fixed-point-free involutions. Malyshev's theorem
on such products \cite{Malyshev} rules this out for
\([5,3,2^{(d-8)/2}]\), including \(d=8\).

For \(E_2\) we give the finite check. The union of the matchings of
two fixed-point-free involutions is a disjoint union of alternating
even circuits, counting a common edge twice. A circuit of length
\(2j\) gives two \(j\)-cycles in their product. Thus every cycle
length has even multiplicity. Fix \(\pi\in[3^5,1]\). If
\(\pi=\alpha\beta\tau\) with all three factors of type \(\delta_{16}\),
then \(\pi\tau=\alpha\beta\) must have this property.
The permutations commuting with \(\pi\) are transitive on its fifteen
moving letters, by permuting and rotating the five cycles. We can
therefore prescribe the partner under \(\tau\) of the fixed letter.
Of the \(13!!=135135\) matchings on the remaining fourteen letters,
none gives even multiplicity for every cycle length of \(\pi\tau\).
The enumeration is given in \cref{sec:check16}.
\end{proof}

\subsection{Products of two permutations}
Choose two rows \(\lambda,\mu\) of a datum \(\Lambda\), choose
\(\sigma\in\lambda,\tau\in\mu\), and replace the two rows by the
type \(\nu\) of \(\sigma\tau\). We call this a \emph{compression}
and denote the resulting datum by \(\Lambda'\). In the compressions
below \(\nu\) is nontrivial. The sign of a permutation of type
\(\lambda\) is \((-1)^{v(\lambda)}\), so
\begin{equation}\label{eq:compression}
 v(\Lambda')=v(\Lambda)-v(\lambda)-v(\mu)+v(\nu)
                 \equiv v(\Lambda)\pmod 2 .
\end{equation}

\begin{lemma}\label{lem:expand}
If \(\Lambda'\) is realizable, so is \(\Lambda\).
\end{lemma}
\begin{proof}
In a realizing tuple for \(\Lambda'\), the factor of the new type
is \(\eta(\sigma\tau)\eta^{-1}\) for some \(\eta\in\Sigma_d\).
Replace it by the consecutive factors \(\eta\sigma\eta^{-1}\) and
\(\eta\tau\eta^{-1}\). Their product is the old factor, so the
generated group contains the old transitive group. The product of
the tuple remains one. Restore the order of the rows as in
\cref{sec:intro}.
\end{proof}

We recall the choices available for \(\nu\).
\begin{lemma}[Edmonds--Kulkarni--Stong]\label{lem:products}
Let \(\lambda,\mu\in P(d)\) and \(b=v(\lambda)+v(\mu)\).
\begin{enumerate}
\item If \(b\le d-1\), one can take \(v(\nu)=b\).
\item If \(b\ge d-1\) and \(b\equiv d-1\pmod2\), one can take
      \(\nu=[d]\).
\item If \(b\ge d\) and \(b\equiv d\pmod2\), one can take
      \(\nu=[d-1,1]\), except when
      \(\lambda=\mu=\delta_d\), in which case one can take
      \(\nu=[d/2,d/2]\).
\end{enumerate}
\end{lemma}
\begin{proof}
In \cite[Lemma~4.2]{EKS} the product has one cycle on each of
\(d-b\) orbits, which gives (i). Parts (ii) and (iii) are
\cite[Corollary~4.4 and Lemma~4.5]{EKS}.
\end{proof}

\subsection{When a short row suffices}
The following consequences of the known classifications will also
be used when compression lowers the genus.
\begin{lemma}\label{lem:shortrow}
Let \(\Lambda\) be compatible of nonnegative genus, with \(d\ge5\).
\begin{enumerate}
\item A row \([d]\) suffices for realizability. A row \([d-1,1]\)
      suffices unless the entire datum is
      \(\{\delta_d,\delta_d,[d-1,1]\}\).
\item Among data with \(k\ge4\) and a row of length two, the only
      exception is \(\{\delta_8,\delta_8,\delta_8,[5,3]\}\).
\item Suppose \(d\) is even and
      \(\Lambda=\{\delta_d,[d/2,d/2],\tau\}\).
      In genus at least two this triple is realizable. In genus one
      the exceptions are precisely
      \[
        d=16,\quad \tau=[3^5,1],\qquad\text{or}\qquad
        d\ge8,\quad \tau=[5,3,2^{(d-8)/2}].
      \]
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) follows from \cite[Propositions~5.2 and~5.3]{EKS}.
For (ii), items (12) and (13) of \cite[Theorem~3.1]{BP} are the
only exceptions with at least four rows, and (13) has degree four.
For (iii) use \cite[Theorems~4.4 and~4.5]{BP}. Of the genus-one
items (7)--(11) in their list, (7) lacks \(\delta_d\) and (9)
lacks \([d/2,d/2]\). Item (10) gives the degree-sixteen case.
Items (8) and (11) give the other family at \(d=8\) and
\(d\ge10\), respectively.
\end{proof}

\subsection{The choice of a compression}
\begin{lemma}\label{lem:compress}
Let \(d\ge5\), \(k\ge4\), and suppose \(v(\Lambda)\) is even and
at least \(2d+2\). If \(\Lambda\) is outside \(E_2,E_3\), there
is a compression to a datum \(\Lambda'\) satisfying at least one
of the following conditions.
\begin{enumerate}
\item The datum \(\Lambda'\) has \(k-1\) rows, is outside \(E_2,E_3\)
      and has \(v(\Lambda')\ge2d+2\).
\item The datum \(\Lambda'\) is realizable by \cref{lem:shortrow}.
\end{enumerate}
\end{lemma}
\begin{proof}
Write \(b_{ij}=v(\lambda_i)+v(\lambda_j)\) for distinct indices.
By \eqref{eq:compression} every datum obtained below has even total
branching.

\emph{A pair with \(b_{ij}\le d-1\).}
Use \cref{lem:products}(i) on that pair. The total branching is
unchanged. If \(k=4\) or \(k\ge6\), the result has three or at
least five rows, respectively, and (i) follows. For \(k=5\) the
same conclusion holds unless the four new rows form \(E_2\) or
\(E_3\).

In this last event the compressed datum has three copies of \(\delta_d\),
at most one of which was just created. Return to the original five rows
and compress two copies of \(\delta_d\) instead. By
\cref{lem:products}(iii) their product can have type \([d/2,d/2]\).
The new total branching is \(2d+2-d+(d-2)=2d\).
The resulting four rows have genus one, so \cref{lem:shortrow}(ii)
applies.

\emph{Every \(b_{ij}\ge d\), with \(k\ge5\).}
Choose any two rows and apply \cref{lem:products}(ii) or (iii).
The remaining rows contribute at least \(d+1\), since two of
them contribute at least \(d\) and at least one more is nontrivial.
The product contributes at least \(d-2\). Thus the new total branching
is at least \(2d-1\), and by parity at least \(2d\).
A full cycle suffices by \cref{lem:shortrow}(i). Otherwise the
product has type \([d-1,1]\) or \([d/2,d/2]\). Neither type occurs
in the sole exceptional datum of \cref{lem:shortrow}(ii), whose
only length-two row is \([5,3]\) in degree eight.

\emph{Every \(b_{ij}\ge d\), with \(k=4\).}
If \(b_{ij}\equiv d-1\pmod 2\) for some pair, compress it to
\([d]\). The other pair contributes at least \(d\), so
\cref{lem:shortrow}(i) applies. We may therefore suppose that
\(b_{ij}\equiv d\pmod 2\) for every pair. Comparing pairs with a
common index shows that all four contributions have the same parity.
Thus \(d\) is even. Four copies of \(\delta_d\) would give only \(2d\).

If there are at most two copies of \(\delta_d\), divide the four rows
into two pairs so that neither pair consists of two such copies.
Compress one pair to \([d-1,1]\). The new total branching is at least
\(d+(d-2)=2d-2\) and at most one \(\delta_d\) remains. This gives
\cref{lem:shortrow}(i).

Finally suppose \(\Lambda=\{\delta_d,\delta_d,\delta_d,\tau\}\).
Compress two copies of \(\delta_d\) to obtain
\(\{\delta_d,[d/2,d/2],\tau\}\). Its total branching is
\(v(\Lambda)-2\ge2d\). If it were exceptional, \cref{lem:shortrow}(iii)
would place the original four rows in \(E_2\) or \(E_3\).
\end{proof}

\begin{proposition}[Reduction in fixed degree]\label{prop:reduction}
Fix \(d\ge2\). If \cref{thm:main} holds in degree \(d\), then
\cref{thm:full} holds in that degree.
\end{proposition}
\begin{proof}
By \cref{prop:exceptions} it remains to realize every datum outside
the three families. For \(d=2\) use \cite[Proposition~5.2]{EKS}.
For \(d=3\) the same result applies if a row is \([3]\). Otherwise
all rows are \([2,1]\), and two can be compressed to \([3]\) without
changing the total branching. Use \cref{lem:expand} to undo this step.
For \(d=4\) the assertion is \cite[Complement~5.6]{EKS} in the given
genus range.

For \(d\ge5\) induct on \(k\), starting with the assumed triple case.
For \(k\ge4\) choose the compression of \cref{lem:compress}. In (i)
the resulting datum is realizable by induction, and in (ii) directly.
Apply \cref{lem:expand} in either case.
\end{proof}

\section{Auxiliary covers and marked points}\label{sec:lifting}

By \cref{prop:reduction} it remains to prove \cref{thm:main}.
We now fix three rows \(\lambda_1,\lambda_2,\lambda_3\) of degree
\(d\) and genus \(g\ge2\). If one row has length one or two, existence
already follows from \cite[Proposition~5.2]{EKS} or
\cite[Theorem~4.5]{BP}, respectively. We shall treat all lengths
together.

In composite degree even a row of length greater than one can have
a nontrivial common divisor. In fact, the greatest common divisors
of all three rows can be large. For example, \([d],[d],[d]\) have
genus \((d-1)/2\) for odd \(d\ge5\). To use Zieve's criterion
\cite[\S3.9]{Petronio}, we will select parts of each row and complete
the selections to partitions of a smaller degree \(s\). If \(s\) is
coprime to a selected part in each row, each completed row has greatest
common divisor one. The lifting theorem allows us to use these
completions by marking the added parts.

\subsection{The two existence results}
Parts of equal size may be distinguished by labels.
Inclusions and differences of lists take multiplicities into account.
For a list \(U\) of positive integers write \(\wt{U}\) for its sum.
For brevity we call parts of sizes one, two and three ones, twos and
threes, respectively. We use \(v\) on its own for an individual
part and \(v(\lambda)\) for the total branching of a row.

\begin{definition}\label{def:primitive}
A row \(Q\) is \emph{primitive} if \(\gcd(Q)=1\).
Its \emph{order} is \(e(Q)=\lcm(Q)\), the order of a permutation
of type \(Q\). A triple of rows is called Euclidean if
\(\sum_i 1/e(Q_i)=1\).
\end{definition}
Primitivity here concerns only the integers in a single row.

\begin{theorem}[{\cite[Theorem~1.3 and Corollary~7.2]{TC}}]\label{thm:zieve}
Let \(Q_1,Q_2,Q_3\) be compatible rows of degree \(s\ge2\).
Each of the following conditions suffices for realizability.
\begin{enumerate}
\item The rows are primitive and the triple is not Euclidean.
\item The degree \(s\) is prime.
\end{enumerate}
\end{theorem}

In the second assertion one may also use \cite[Theorem~1.1]{SWZ}
if all rows are nontrivial. If one row consists of ones, compatibility
forces the other two to consist of a single part each. A cycle and its
inverse give the realization.

\begin{lemma}[{\cite[Lemma~10.2]{TC}}]\label{lem:euclidean}
A compatible Euclidean triple of primitive rows in degree \(s\ge2\)
has genus zero. Up to permutation its orders are
\begin{equation}\label{eq:orders}
                 (3,3,3),\qquad (2,4,4),\qquad (2,3,6).
\end{equation}
Each row of order \(e\) is \([1,e^{(s-1)/e}]\).
\end{lemma}
\begin{proof}
All orders are at least two since the reciprocals sum to one.
In increasing order the first is at most three. If it is three all
orders are three. If it is two, the next order is three or four.
These give exactly \eqref{eq:orders}.
A part \(v\) in a row of order \(e\) contributes a nonnegative
quantity \(1-v/e\). For \(e=2,3,4\) primitivity forces a one.
For \(e=6\) a primitive row without a one contains both two and
three, whose contributions sum to more than \(1-1/6\).
Consequently the sum in each row is at least \(1-1/e\), with
equality precisely for the stated row. If the genus is \(\gamma\),
the sum over the three rows is
\(s+2-2\gamma-s\sum_i1/e(Q_i)=2-2\gamma\).
The three lower bounds sum to two. This gives all the equalities.
\end{proof}

\subsection{Lifting from a smaller degree}
\begin{definition}\label{def:gap}
We call \(s\) a \emph{gap} for \(d\) if
\[
                0<s<d/2,\qquad p=d-s\text{ is prime},\qquad p\ge5 .
\]
A marked auxiliary cover of degree \(s\) is a possibly disconnected
cover of \(\PP^1_{\CC}\), unramified off \(0,1,\infty\), with specified
points of the three fibres marked. In permutation notation a mark
specifies a cycle, possibly of length one. We underline its length.
A mark is counted in the weight and length of its auxiliary row.
\end{definition}

\begin{theorem}[Lifting with a small auxiliary cover, {\cite[Theorem~2.1]{TC}}]
\label{thm:lift}
Let \(\lambda_1,\lambda_2,\lambda_3\) be compatible of genus \(g\) in degree \(d\),
and let \(s\) be a gap for \(d\). On a marked auxiliary cover of degree
\(s\) write \(U_i\) for the list of all unmarked local degrees over the
\(i\)-th value. Let its connected components have genera \(\gamma_j\)
and let \(r_j\) be the number of marks on the \(j\)-th component.
If
\begin{equation}\label{eq:lift}
 U_i\subseteq \lambda_i\quad(1\le i\le3),\qquad
 r_j\ge1\quad\text{for every }j,\qquad
                  \sum_j(\gamma_j+r_j-1)\le g ,
\end{equation}
then \(\lambda_1,\lambda_2,\lambda_3\) are realizable by a connected cover of degree \(d\).
\end{theorem}

The theorem uses a degree-\(p\) central map reducing to Frobenius
in characteristic \(p\). The unmarked points persist under lifting.
A marked point is used for an attachment and its local degree need
not occur in the prescribed row. In the genus calculation the first
attachment joins a component to the central tree. Each further
attachment of the same component adds one independent circuit.
We call \(\gamma_j+r_j-1\) the contribution of the component.
In particular, a sphere with three marks and a torus with two marks
both contribute two. We use only the range \(s<p\) of the lifting
theorem. There is no condition on the common divisors of the \(\lambda_i\).

\Needspace{14\baselineskip}
\begin{example}\label{ex:45}
In degree \(45\) consider the three rows
\[
               [1,2^{22}],\qquad[3^{15}],\qquad[5^4,25].
\]
Their lengths sum to \(43\), so \(g=2\). The last two rows have
greatest common divisors three and five. Take \(p=41\) and \(s=4\).
On four letters the permutations \(A=(12)(34)\) and \(B=(123)\)
generate a transitive group and \(AB=(2\,4\,3)\).
Taking \((AB)^{-1}\) in the last position gives an auxiliary sphere.
The following table records all the choices.
\[
\begin{array}{c|c|c|c}
 i&\text{auxiliary row}&U_i&\lambda_i\setminus U_i\\ \hline
 1&[2,2]&[2,2]&[1,2^{20}]\\
 2&[3,\mk{1}]&[3]&[3^{14}]\\
 3&[\mk{3},\mk{1}]&\varnothing&[5^4,25]
\end{array}
\]
The last row supplies no parts. All three marks together contribute
two, so \cref{thm:lift} applies.
\end{example}

\begin{corollary}\label{cor:completion}
Suppose \(g\ge2\) and \(s\ge2\) is a gap. Select a sublist \(U_i\) of
each \(\lambda_i\) of weight less than \(s\) and set
\(Q_i=U_i\cup\{\mk{s-\wt{U_i}}\}\). If
\begin{equation}\label{eq:completion}
         \sum_i\ell(Q_i)=s+2-2(g-2)
\end{equation}
and the \(Q_i\) satisfy one of the conditions of \cref{thm:zieve},
then the original triple is realizable. The same holds if in one row
we take a sublist of weight \(s\) without adding a mark and replace
the right hand side of \eqref{eq:completion} by \(s+2-2(g-1)\).
\end{corollary}
\begin{proof}
The auxiliary genus is \(g-2\) in the first case and \(g-1\) in
the second. Apply \cref{thm:zieve} to the complete rows, specifying
one point of the indicated degree whenever a mark is required.
The contributions are \((g-2)+3-1\) and \((g-1)+2-1\),
respectively. Both are \(g\), so \cref{thm:lift} applies.
\end{proof}

For large even \(d\) we shall choose \(p\) so that the coprimality
condition holds in all three rows at once. For odd \(d\) the gap
\(s\) is even, so a selection of twos can only be completed by an
even part. We shall also use auxiliary spheres and tori with two
marks in the same fibre. Before separating the two parities we treat
a genus-two case in which all three rows have large minimum parts.

\section{Periods and triangulations in genus two}\label{sec:periods}

The following special case of \cite[Theorem~1.1]{RS} will suffice.
We include a proof in genus two. The bound on the degree after
removing periods follows directly from the genus, and the construction
uses only one residual piece and copies of a single period.
We use the marked triangles of \cite[\S3]{RS} and a subset of
the certificates accompanying that paper.

\begin{proposition}\label{prop:boundary}
Let \(\lambda_1,\lambda_2,\lambda_3\) be compatible of genus two. If
\begin{equation}\label{eq:min}
                    \sum_{i=1}^3\frac1{\min \lambda_i}\le1 ,
\end{equation}
then the triple is realizable.
\end{proposition}

\subsection{Removing periods}
Order the minima increasingly. If the first is at least three, the
triple dominates \((3,3,3)\) coordinatewise. Otherwise the first is
two, the second is at least three, and if the second is three the last
is at least six. We can therefore fix
\[
    m=(m_1,m_2,m_3)\in\{(3,3,3),(2,4,4),(2,3,6)\},
    \qquad \min \lambda_i\ge m_i .
\]
Here \(m_i\) is a lower bound on parts. It need not be the order
of the row or even a divisor of the degree.

\begin{definition}\label{def:period}
Put \(L=\lcm(m_1,m_2,m_3)\). The \emph{period} of \(m\) is the
triple of rows \(I_i=[m_i^{L/m_i}]\) of degree \(L\).
The \emph{residual triple} \(Q\) is obtained by removing as many
periods as possible, with the same number removed from every row.
Write \(D\) for its degree.
\end{definition}

\begin{lemma}\label{lem:bound}
The residual rows are nonempty, have total length \(D-2\), and satisfy
\[
       5\le D\le \max_i\{L-m_i+2m_i(m_i+1)\}\le84 .
\]
\end{lemma}
\begin{proof}
A period has \(L\sum_i1/m_i=L\) parts, so each removal preserves
the difference two between degree and total length. Hence \(D>0\).
All three rows have weight \(D\), which implies \(D-2\ge3\).
Write
\begin{equation}\label{eq:excess}
 E_i=D-m_i\ell(Q_i)=\sum_{v\in Q_i}(v-m_i),\qquad
              E_i\ge0,\qquad \sum_i E_i/m_i=2 .
\end{equation}
Some row \(j\) has fewer than \(L/m_j\) parts of size \(m_j\).
These parts have weight at most \(L-m_j\). Every larger part
satisfies \(v\le(m_j+1)(v-m_j)\). Thus
\[
 D\le L-m_j+(m_j+1)E_j\le L-m_j+2m_j(m_j+1),
\]
giving the assertion.
\end{proof}

\subsection{Marked triangles}
For this construction take indices on the colours cyclically modulo
three. Give each of \(n\) positive and \(n\) negative triangles one
vertex of each colour, in opposite cyclic orders on the two signs.
An edge has the colour of the opposite vertex. Three bijections
\(D_i\) from the positive triangles to the negative ones specify the
identifications of the edges of colour \(i\), matching the endpoints by
colour. Every vertex link is an alternating cycle of positive and
negative corners. Thus the resulting space is a closed oriented
surface, possibly disconnected. Its vertex degrees will count positive
corners, half the number of all corners at the vertex.

As in \cite[Lemma~3.1]{RS}, the permutations of positive triangles
\begin{equation}\label{eq:D}
                X_i=D_{i+1}^{-1}D_{i+2}
\end{equation}
have product one. The cycles of \(X_i\) traverse the positive corners
of the vertices of colour \(i\). Two consecutive edge crossings take
a positive triangle to another one by an \(X_i\), its inverse or
the identity. Consequently the components correspond to the orbits
of the generated group.

\begin{definition}\label{def:piece}
For a triple of weight \(N\) per row with every part at least two,
write the \(i\)-th row in increasing order as
\([x_1,\ldots,x_l]\), suppressing \(i\). A \emph{piece} for the
triple is a connected surface of the above kind with \(n=N+1\),
a distinguished positive triangle on the left and a distinguished
negative triangle on the right. In each colour their vertices are
distinct and have respective degrees \(x_1-1\) and \(2\).
The other vertices of that colour have degrees
\(x_2,\ldots,x_l\) with multiplicity.
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, line join=round, line cap=round,scale=1.08]
\foreach \xx/\nn/\first/\gap/\phase in {0/4/45/0/1,4/6/-30/0/0,8.6/8/0/10/0}{
  \begin{scope}[xshift=\xx cm]
  \pgfmathtruncatemacro{\last}{\nn-1}
  \foreach \i in {0,...,\last}{
    \pgfmathsetmacro{\lo}{\first+360*\i/\nn}
    \pgfmathsetmacro{\hi}{\first+360*(\i+1)/\nn}
    \pgfmathtruncatemacro{\negative}{mod(\i+\phase,2)}
    \ifnum\negative=1
      \def\sign{-}\def\shadecol{BurntOrange!22}
    \else
      \def\sign{+}\def\shadecol{MidnightBlue!15}
    \fi
    \ifnum\i=\gap
      \draw[black!65,densely dashed] (0,0)--(\lo:1.08) arc (\lo:\hi:1.08)--cycle;
      \node[black!60] at ({(\lo+\hi)/2}:.72) {\(\sign\)};
      \draw[black!60] ({(\lo+\hi)/2-13}:.55)--({(\lo+\hi)/2+9}:.91);
    \else
      \draw[draw=black!85,fill=\shadecol] (0,0)--(\lo:1.08) arc (\lo:\hi:1.08)--cycle;
      \node at ({(\lo+\hi)/2}:.72) {\(\sign\)};
    \fi
  }
  \fill (0,0) circle[radius=1.25pt];
  \end{scope}
}
\draw[ultra thick,MidnightBlue] (8.6,0)--++(0:1.08);
\draw[ultra thick,MidnightBlue] (8.6,0)--++(135:1.08);
\node at (2,0) {\(+\)};
\node at (6.3,0) {\(\longrightarrow\)};
\node at (0,-1.43) {right, degree \(2\)};
\node at (4,-1.43) {left, degree \(3\)};
\node at (8.6,-1.43) {degree \(4\)};
\end{tikzpicture}
\caption{The corners at one colour when \(x_1=4\).
The crossed sectors are removed. In the last diagram the heavy
radii separate the three corners from the first piece and the
five from its successor.}
\label{fig:corners}
\end{figure}

\begin{lemma}\label{lem:glue}
Given pieces for the residual triple and its period, one can realize
the residual triple with any nonnegative number of periods restored.
\end{lemma}
\begin{proof}
Arrange one residual piece and the prescribed number of period pieces
in cyclic order. At each joint delete the open right triangle of one
piece and the open left triangle of its successor. Identify their
boundary circles by colour. A triangle has three distinct vertices,
and its sides are distinct since they have different colours. The two
distinguished triangles of a piece have disjoint closures by
\cref{def:piece}. The surgery thus applies also to a cycle consisting
of one piece. Each punctured surface is connected. The identifications
give a connected surface and respect orientation because the removed
triangles have opposite signs.

Fix a colour. At the joint preceding a row \([x_1,\ldots,x_l]\)
the two vertices become a single vertex of degree
\[
                         2+(x_1-1)-1=x_1 .
\]
Exactly one positive corner has been deleted, as in
\cref{fig:corners}. The remaining vertices
in the row retain their degrees. Each piece of weight \(N\) has lost
exactly one positive and one negative triangle, leaving \(N\) of each
sign. The permutations in \eqref{eq:D} on the resulting surface
give a transitive product-one triple on the required number of
letters with all the required cycle lengths.
\end{proof}

\begin{lemma}[Finite construction]\label{lem:pieces}
Every residual triple in \cref{lem:bound} and each of the three periods
has a piece.
\end{lemma}
\begin{proof}
For each value of \(D\) up to the stated bound and each row length
\(l\ge1\), form all partitions of \(E=D-m_i l\) into at most \(l\)
positive integers, allowing the empty list for \(E=0\).
By \eqref{eq:excess} it suffices to take \(0\le E\le 2m_i\).
Pad with zeros and add \(m_i\) to each entry. This gives exactly
the rows in question, since subtracting \(m_i\) recovers the list
of increments. In the Cartesian product keep total length \(D-2\)
and require \(Q_j(m_j)<L/m_j\) for at least one \(j\).
The finite enumeration and verification described in
\cref{sec:blocks} give
\begin{equation}\label{eq:counts}
\begin{array}{c|r|r|r}
m&L&\text{largest }D&\text{ordered residual triples}\\ \hline
 (3,3,3)&3&24&83\\
 (2,4,4)&4&40&172\\
 (2,3,6)&6&84&382
\end{array}
\end{equation}
Each entry in the enumeration has a verified piece.
After identifying repeated ordered triples between the three lists
and including the periods, there are \(602\) distinct pieces.
\end{proof}

\begin{example}\label{ex:piece}
For the three rows \([5],[5],[5]\) take the following image lists
of \(D_1,D_2,D_3\), indexing the triangles of either sign from zero.
\[
 (5,0,4,1,2,3),\qquad (0,1,2,3,4,5),\qquad(1,2,3,0,5,4).
\]
The left and right labels are \(0\) and \(4\). In each colour the
cycles have lengths four and two. The positive triangle \(0\) lies
at the vertex of degree four and the negative triangle \(4\) at the
vertex of degree two. Closing this piece alone yields three cycles
of length five, one in each row.
\end{example}

\begin{proof}[Proof of \cref{prop:boundary}]
Choose \(m\) as above. By \cref{lem:bound,lem:pieces} both required
pieces exist. Restore all removed periods by \cref{lem:glue}.
\end{proof}

\section{Restrictions on the shortest parts}\label{sec:prefix}

Suppose that \(\lambda_1,\lambda_2,\lambda_3\) form a counterexample to
\cref{thm:main}. This assumption will remain in force through
\cref{sec:odd}. Put
\begin{equation}\label{eq:params}
 g=2+a=1+G,\qquad G=a+1,\qquad
                 \ell_1+\ell_2+\ell_3=d-2G .
\end{equation}
Here \(a\) is a nonnegative integer. We have \(d\ge5\), and \(d\)
is composite by \cref{thm:zieve}. By \cref{prop:boundary},
\begin{equation}\label{eq:short}
             a=0\quad\Longrightarrow\quad
                      \sum_{i=1}^3 1/\min \lambda_i>1 .
\end{equation}
In particular there is a one or a two somewhere when \(g=2\).

\subsection{A bound from two rows}

We use embedded bipartite graphs as follows. On a closed oriented surface
with a cellularly embedded bipartite graph, label the edges. The rotations
of the edges at the black and white vertices give permutations \(R,S\)
of the edge labels. A face of perimeter \(2v\) contributes a cycle of
length \(v\) to \((RS)^{-1}\), counting both occurrences of a bridge.
Indeed a step at each of the two colours advances the facial walk by
two sides. A connected component of the graph gives one orbit.
Thus the vertex degrees give the first two rows, and the half-perimeters
give the third. We use the following result with the face lengths free.

\begin{lemma}[{\cite[Lemma~9.2]{TC}}]\label{lem:maps}
Let \(U,V\in P(s)\) and \(J=\ell(U)+\ell(V)\).
If \(J>s\), there is a bipartite forest with these two vertex degree
lists, each tree embedded with one face on its own sphere.
If \(\gamma\ge0\) is integral and \(f=s+2-J-2\gamma\ge1\),
there is a connected bipartite map with these degree lists and
\(f\) faces on a surface of genus \(\gamma\).
\end{lemma}

\begin{definition}\label{def:prefix}
For a gap \(s\), order each row increasingly and let \(H_i=H_i(s)\)
be the least number of initial parts with sum at least \(s\).
Let \(F_i=F_i(s)\) be the largest length of a sublist of weight exactly
\(s\), taking \(F_i=-\infty\) if no such sublist exists. Write
\[
 B_i=B_i(s)=\max\{H_i,F_i+2\},\qquad
                  u_i=\lambda_i(1),\qquad m_i=\lambda_i(2).
\]
\end{definition}

For every integer \(k\in[1,H_i]\) there is a choice of \(k\) auxiliary
parts with one mark in row \(i\). Take the first \(k-1\) parts and
complete their weight to \(s\) by the marked part. We call this a
\emph{completed prefix}. We shall also use exact selections of weight
\(s\) with no mark.

\begin{lemma}\label{lem:two}
For each gap \(s\) and all distinct \(i,j\),
\begin{equation}\label{eq:two}
 B_i+B_j\le s-2a,\qquad 2G\le s,\qquad
                 u_i\le s-2G,\qquad H_i\ge s\ell_i/d .
\end{equation}
\end{lemma}
\begin{proof}
We give the two-row argument of \cite[Lemma~14.1]{TC} for the
present hypotheses. In each of two rows take a completed prefix
or an exact selection. Let \(J\) count the parts chosen in the two
rows, including \(e\le2\) marks. Apply \cref{lem:maps}, marking
every face in the third row. If \(J>s\), each tree has one marked
face. The total contribution in \eqref{eq:lift} is \(e\le g\),
a contradiction.

Thus \(J\le s\). Choose \(f\in\{1,2\}\) of the parity of \(s+2-J\).
The connected map of \cref{lem:maps} has genus \((s+2-J-f)/2\).
Counting the marked faces, its contribution is
\[
 \frac{s+2-J-f}{2}+f+e-1
       =e+\ce{\frac{s+1-J}{2}} .
\]
This must exceed \(2+a\). Equivalently \(J-2e\le s-4-2a\).
The maximum of the number of selected parts minus twice the number
of marks in row \(i\) is \(\max\{H_i-2,F_i\}=B_i-2\).
The choices are independent. Adding the two maxima gives the first
inequality of \eqref{eq:two}.

Since \(B_i,B_j\ge1\), we have \(2+2a=2G\le s\).
If \(u_i\ge s\) then \(F_i\ge s\), which is impossible.
Hence \(H_i\ge u_i+1\), and using \(B_j\ge1\) proves the bound
on \(u_i\). The mean of the first \(H_i\) parts is at most
\(d/\ell_i\) and at least \(s/H_i\). This gives the last assertion,
also for a constant row.
\end{proof}

\begin{definition}\label{def:supply}
At a gap \(s\) we say that a row \(\lambda_i\) \emph{supplies} a positive
integer \(j\)
if \(\lambda_i(j)\ge\fl{s/j}\).
\end{definition}

\begin{corollary}\label{cor:supply}
If row \(i\) supplies \(j\) at \(s\), then
\begin{equation}\label{eq:supply}
 B_i\ge\fl{s/j}+1+\ind_{j\mid s},
\end{equation}
where the last summand is one if \(j\mid s\) and zero otherwise.
No counterexample admits a gap of one or two.
\end{corollary}
\begin{proof}
If \(j\nmid s\), the shortest \(\fl{s/j}\) parts have sum less
than \(s\). If \(j\mid s\), take \(s/j\) parts of size \(j\)
as an exact selection. A gap of one contradicts \(2G\le s\).
At a gap of two we have \(a=0\) and all \(B_i=1\), so no row
has a one or a two. This contradicts \eqref{eq:short}.
\end{proof}

\subsection{Primes and gaps}

\begin{lemma}\label{lem:window}
For every composite \(d\ge1000\), the least gap \(h\) exists
and \(h\le d/40\).
If \(d\) is even, there is also a gap \(s\) such that
\begin{equation}\label{eq:gap}
          d/4<s<d/2,\qquad \gcd(s,210)=1 .
\end{equation}
If \(d\ge10^6\) is odd, there are gaps divisible by four,
divisible by eight, and relatively prime to \(15\), respectively,
each less than \(d/50\).
\end{lemma}
\begin{proof}
For \(d\ge10^6\) we use the following consequence of
\cite[Proposition~8.1]{TC}. Given \(1\le q\le216\),
any reduced residue class modulo \(q\) and
\(0.17d\le x<d\), there is a prime in that class in
\[
                    (x,x+\varphi(q)d/2500),
\]
where \(\varphi\) denotes Euler's totient. Take \(x=0.98d\).
Modulus one gives \(h<d/50\). For odd \(d\) prescribe the
class of \(d\) modulo eight. This gives a multiple of eight,
which is also a multiple of four. For modulus fifteen choose the
prime to avoid \(0\) and \(d\) modulo both three and five.
The two choices combine by the Chinese remainder theorem.
All three intervals end below \(d\).

For even \(d\) use \(x=0.60d\), prescribing a class modulo \(105\)
which avoids \(0\) and \(d\) at each of \(3,5,7\).
As \(\varphi(105)=48\), the chosen prime lies between \(d/2\)
and \(3d/4\). The gap is odd and satisfies \eqref{eq:gap}.
For \(1000\le d<10^6\) the sieve in \cref{sec:sieve} gives
the required gaps.
\end{proof}

\section{Completing the three rows in even degree}\label{sec:even}

We adapt the prefix estimates of \cite[\S\S14--15, 18]{TC}
to rows with arbitrary common divisors.
Suppose that \(d\) is even. We first take \(d\ge1000\).
Two different gaps will be useful. A short one bounds the smallest
part in each row. A longer one then permits primitive completions of
all three rows at the same degree.

\subsection{A common degree for primitive rows}

\begin{lemma}\label{lem:smallmin}
If \(d\ge1000\) is even, each \(\ell_i\ge2d/15\) and
each \(\min \lambda_i\le7\).
\end{lemma}
\begin{proof}
Let \(h\le d/40\) be the least gap, as in \cref{lem:window}.
It is odd. At most one row contains at least \((h+1)/2\) twos.
Indeed, in either of two such rows the shortest \((h-1)/2\) parts
would have sum at most \(h-1\). This would give a pair of prefix
lengths of sum greater than \(h\), contrary to \eqref{eq:two}.
In every row
\[
  2\ell_i\le d+u_i,\qquad 3\ell_i\le d+2u_i+m_i ,
\]
by counting first the parts below two and then those below three.
At least two rows have \(m_i<h/2\). Using \(u_i\le h-2G\),
we see that the two largest lengths in decreasing order are bounded
by
\[
                \frac{d+h-2G}{2},\qquad
                \frac{d+2h-4G+h/2}{3},
\]
respectively. Subtracting these bounds from \(d-2G\) leaves
\(d/6-4h/3+G/3\ge2d/15\). A smallest part is at most the
mean \(d/\ell_i\le15/2\).
\end{proof}

Fix a gap \(s\) as in \eqref{eq:gap} and write \(p=d-s\).
All prefix lengths below refer to \(s\). Every completed prefix
with at least two parts contains a smallest part of its original
row. Its greatest common divisor divides this part and \(s\).
By \cref{lem:smallmin} and \(\gcd(s,210)=1\), it is one.
The same assertion holds for an initial segment of weight exactly
\(s\), with no mark. The length bounds we shall use are
\begin{equation}\label{eq:K}
 H_i\ge s\ell_i/d>d/30,\qquad
 T=H_1+H_2+H_3,\qquad K=s+2-2a\ge6 .
\end{equation}
For the last inequality, \(2+2a=2G\le h\le d/40\)
whereas \(s>d/4\).

\begin{lemma}\label{lem:enough}
We have \(T<K\).
\end{lemma}
\begin{proof}
Assume \(T\ge K\). We can choose integers \(2\le k_i\le H_i\)
of sum \(K\) by starting with two in each row and distributing
\(K-6\) units among the remaining capacities. Complete each prefix
to weight \(s\). The resulting rows are primitive and their genus is
\((s+2-K)/2=a\). By \cref{cor:completion} the only possible
obstruction to this construction is a Euclidean triple.

By \cref{lem:euclidean} we now have \(a=0\). The completed rows
are \([1,e_i^{(s-1)/e_i}]\) for orders \(e_i\) as in
\eqref{eq:orders}. Each \(k_i=1+(s-1)/e_i\) is greater than three.
Hence among the \(k_i-1\) actual parts in each row there is an
\(e_i\). Since these are initial segments, all subsequent parts
are at least \(e_i\), and the only possible part less than \(e_i\)
in the entire original row is a single one. At least one row must
contain this one, for otherwise the sum in \eqref{eq:short}
would be at most \(\sum 1/e_i=1\).

Fix such a row \(i\). Its marked part has size \(e_i\). We claim
that a further actual part of size \(e_i\) is available.
For the original rows we have
\begin{equation}\label{eq:markedexcess}
 \sum_{j=1}^3\sum_{v\in \lambda_j}\left(\frac{v}{e_j}-1\right)
       = d-\sum_j\ell_j=2 .
\end{equation}
The total absolute value of the negative terms is less than three.
Thus the positive terms have sum less than five.
If no further \(e_i\) were available, the parts left after the
prefix in row \(i\), of total weight \(p+e_i\), would all be at
least \(e_i+1\). For such \(v\) we have
\[
 \frac{v}{e_i}-1\ge\frac{v}{e_i(e_i+1)} .
\]
These terms alone would contribute at least
\((p+e_i)/(e_i(e_i+1))>5\), since \(p>500\) and \(e_i\le6\).
This proves the claim.

Take all \(k_i\) parts in this row without a mark. In each of the
other two rows decrease \(k_j\) by one and form the completed prefix
of this new length. All rows remain primitive and the length sum
is \(K-2=s\). The auxiliary genus is one, excluding Euclidean
orders by \cref{lem:euclidean}. Two marks now suffice by
\cref{cor:completion}, a contradiction.
\end{proof}

\subsection{The sizes at which the prefixes stop}

\begin{proposition}\label{prop:largeeven}
There is no counterexample of even degree \(d\ge1000\).
\end{proposition}
\begin{proof}
Let \(v_i\) denote the \(H_i\)-th part of row \(i\) and put
\(R=\sum_i 1/v_i\). We have \(v_iH_i\ge s\).
After the first \(H_i\) parts have been deleted, the remaining
weight is at most \(p\) and the remaining parts are at least \(v_i\).
Consequently \cref{lem:enough} gives
\begin{equation}\label{eq:last}
 sR\le T\le s+1-2a,\qquad d-2G\le T+pR,
 \qquad p(1-R)\le3 .
\end{equation}

We show that \(R=1\). For three increasing positive denominators a sum
below one is at most \(41/42\). Indeed, with first denominator at least
three the largest such sum is that for \((3,3,4)\).
With first denominator two, the second is at least three.
For second denominator three or four the nearest sums below one
occur at \((2,3,7)\) or \((2,4,5)\), respectively. A second
denominator of at least five gives at most \(9/10\).
Since \(p>500\), \eqref{eq:last} excludes all these possibilities.
A sum above one, apart from a denominator one or two denominators
equal to two, is at least \(31/30\), attained at \((2,3,5)\).
This contradicts \(s>250\) and \(sR\le s+1\).
With a denominator one the sum of the three lower bounds
\(\ce{s/v_i}\) is at least \(s+2\). The same holds for two
denominators equal to two because \(s\) is odd.

Thus the \(v_i\) are one of the triples in \eqref{eq:orders}.
Write \(M=\lcm(v_1,v_2,v_3)\), so \(M=3,4\) or \(6\).
Since \(s\) is coprime to six, \(s\equiv\pm1\bmod M\).
For \(s\equiv1\) the sum of the three ceilings is
\((s-1)\sum_i1/v_i+3=s+2\). For \(s\equiv-1\) it is \(s+1\).
Only the latter is possible. By \eqref{eq:last} we must have
\(a=0\), \(T=s+1\), and
\[
                      H_iv_i=s+1\qquad(1\le i\le3).
\]
The weight of each prefix is therefore \(s\) or \(s+1\).
If it is always \(s+1\), every part in each prefix equals its last
part. This gives \(\min \lambda_i=v_i\) for all \(i\), contrary to
\eqref{eq:short}. Take a prefix of weight \(s\) without a mark.
In the two other rows use completed prefixes of lengths \(H_j\)
and \(H_k-1\). These lengths exceed one by \eqref{eq:K}.
We have three primitive rows of total length \(s\), so the auxiliary
genus is one. Apply \cref{lem:euclidean,cor:completion}.
\end{proof}

\subsection{Small even degrees}

For the bounded range we can require that the gap itself be prime.
The following finite statements and their verification use only the
degree and three integer prefix lengths. We give the details of their
enumeration in \cref{sec:evencheck}.

\begin{lemma}\label{lem:evencheck}
Let \(6\le d<1000\) be even.
There is a gap equal to one or to a prime. Take the least such gap
\(s\). If \(s>1\), put \(t=s+1\) and \(D=d-t\). Then \(d>2t\).
For any three positive integers \(H_i\) of sum \(t\) and any
index \(j\) with \(H_j\ge2\), set
\begin{equation}\label{eq:lowerlast}
       w_j=\fl{t/H_j}+1,\qquad
       w_i=\ce{t/H_i}\quad(i\ne j).
\end{equation}
If \(s=3\), replace any \(w_i=3\) by four. Then
\(\sum_i\fl{D/w_i}<D-2\).
\end{lemma}

\begin{proposition}\label{prop:smalleven}
There is no counterexample of even degree below \(1000\).
\end{proposition}
\begin{proof}
Use the gap in \cref{lem:evencheck}. By \cref{cor:supply} it is an
odd prime. Put \(T=\sum H_i\). We claim
\begin{equation}\label{eq:shortT}
                      s-2a\le T\le t-2a .
\end{equation}
Indeed \(T\ge s-2Gs/d>s-1-a\), which implies the lower bound.
If \(T\ge s+2-2a\), choose lengths between \(1\) and \(H_i\)
of sum \(s+2-2a\). This is possible since \(2a+2\le s\).
Three completed prefixes give genus \(a\) in prime degree \(s\),
contradicting \cref{cor:completion}.

If the first \(H_i\) parts in some row have weight \(s\), then
\(H_i\le F_i\le s-3-2a\) by \eqref{eq:two}. Keep these parts
without a mark. In the two other rows choose positive lengths at most
\(H_j,H_k\) with sum \(s-2a-H_i\). The upper capacities suffice
by \eqref{eq:shortT}, and the required sum is at least three.
The resulting genus is \(a+1\), again giving a contradiction.

All prefixes thus weigh at least \(t\). Denoting their last parts by
\(v_i\) gives
\[
 v_i H_i\ge t,\qquad
 \ell_i\le H_i+\fl{D/v_i}\le dH_i/t,\qquad
             2+2a\ge d(t-T)/t .
\]
If \(a\ge1\), the rightmost expression is greater than
\(4a\ge2+2a\), since \(t-T\ge2a\) and \(d>2t\).
Thus \(a=0\), and \(d>2t\) also forces \(T=t\).

If every prefix were constant, we would have
\(\min \lambda_i\ge t/H_i\) and \(\sum_i1/\min \lambda_i\le T/t=1\).
By \eqref{eq:short} at least one prefix, say the \(j\)-th, is
nonconstant. Its last part is strictly greater than its mean,
so \(v_j>t/H_j\). The other last parts are at least \(t/H_i\).
For \(s=3\), no part can be three since \(F_i\le s-3-2a=0\).
Thus \(v_i\ge w_i\) with the bounds of \cref{lem:evencheck}.
It follows that
\[
                 \sum_i\ell_i\le t+\sum_i\fl{D/w_i}<d-2,
\]
contradicting \(a=0\).
\end{proof}

\section{Marked covers of even auxiliary degree}\label{sec:systems}

For odd composite \(d\) every gap is even. We describe the covers
we will use, specifying the number of parts to be taken from each of
the three original rows. Call these rows \(A,B,C\), in an order that
may depend on the construction. Write \(A(j),B(j),C(j)\) for
multiplicities as in \cref{def:data}. In a row with \emph{ordinary
length} \(v\), a displayed list \(E\) of exceptions in degree \(s\)
is completed by \((s-\wt{E})/v\) parts of size \(v\).
The exceptions include all marked parts unless stated otherwise.
The numerical entries of \eqref{eq:residues} and \eqref{eq:pairs}
are checked in \cref{sec:tablechecks}.

\subsection{Three rows with threes}

\begin{lemma}\label{lem:threes}
At an even gap \(h\ge4\) the three rows cannot all supply three.
\end{lemma}
\begin{proof}
Suppose all three supply three. For \(h=4\) take
\((123),(134)\) and the inverse of their product, marking the
fixed point of each. The rows all have type \([3,1]\), the first
two permutations generate a transitive group, and the genus is zero.
For \(3\mid h\), use the torus with all parts three given by
\cite[Lemma~14.2]{TC}, and mark one point.

In the remaining cases \(h\ge8\). We use the two completions in
\cite[Lemma~14.4]{TC} with the following choice of marks.
If \(g=2\), then \eqref{eq:short} supplies a part \(y=1\) or \(2\)
in one row, say \(A\). If \(g>2\) put \(y=1\), choose any row as
\(A\) and mark also the first \(y\) in \(A\) in the following table.
The ordinary lengths are \(3,3,3\).
\begin{equation}\label{eq:three}
\begin{array}{c|ccc|c}
  & A & B & C & \text{genus}\\ \hline
 h\equiv 2y\bmod3 &[y,\mk{y}]&[\mk{3-y}]&[\mk{3-y}]&0\\
 h\equiv y\bmod3 &[y]&[\mk{y}]&[\mk{9-2y}]&1
\end{array}
\end{equation}
In the first line \(h-2y\) and \(h-(3-y)\) are positive multiples
of three. In the second line \(h-y\) and \(h-(9-2y)\) are
positive multiples of three. Every row has a three, and all
exceptions are relatively prime to three. Over the three rows
the sum of \(3-v\) over parts \(v\) is six in the first line and
zero in the second, giving the indicated genera.
In the first line one of the rows contains both a two and a three,
so the orders are at least three with one at least six.
In the second line \cref{lem:euclidean} excludes Euclidean orders.
By \cref{thm:zieve} the completed triples are realizable.
There are three marks on the sphere or two on the torus, with
one further mark if \(g>2\). The contribution is at most \(g\),
contradicting \cref{thm:lift}.
\end{proof}

\subsection{One row of twos}

\begin{lemma}\label{lem:tori}
Suppose \(A\) supplies two at an even gap \(h\ge4\).
Then \(B,C\) cannot supply four and four, respectively,
nor can they supply three and six, respectively.
\end{lemma}
\begin{proof}
We list the required tori from \cite[Lemmas~14.2 and~14.3]{TC}.
In row \(A\) use \(h/2\) twos. The second and third rows have the
ordinary lengths indicated, apart from the exceptions shown.
\begin{equation}\label{eq:tori}
\begin{array}{c|c|cc}
 \text{ordinary lengths} & \text{degree} & B & C\\ \hline
 (2,4,4)&4k&\varnothing&\varnothing\\
 (2,4,4)&4k+2&[\mk{2}]&[\mk{6}]\\
 (2,3,6)&6k&\varnothing&\varnothing\\
 (2,3,6)&6k+2&[\mk{2}]&[\mk{8}]\\
 (2,3,6)&6k+4&[\mk{4}]&[\mk{4}]
\end{array}
\end{equation}
Here \(k\ge1\), with \(k=0\) allowed in the last line.
For the latter case take \(S=(1234)\) in row \(B\) and
\(R=S^2\) in row \(A\). Then \(RS\) is a four-cycle.
In a line with no exceptions mark any one point.
For a row of ordinary length \(j\) at most \(\fl{h/j}\)
ordinary parts are used. Each torus has one or two marks, so
\cref{thm:lift} gives a contradiction.
\end{proof}

\begin{lemma}\label{lem:axes}
At a gap \(s=4w\) the three inequalities
\(A(2)\ge2w,\ B(3)\ge w,\ C(3)\ge w\)
cannot hold together. At a gap \(s=8w\) the same holds for
\(A(2)\ge4w,\ B(3)\ge2w,\ C(4)\ge2w\).
\end{lemma}
\begin{proof}
The two spheres of \cite[Proposition~12.4(i)]{TC} used here have
rows
\begin{equation}\label{eq:axes}
\begin{array}{c|ccc}
 s & A & B & C\\ \hline
 4w&[2^{2w}]&[3^w,\mk{w}]&[3^w,\mk{w}]\\
 8w&[2^{4w}]&[3^{2w},\mk{w},\mk{w}]&[4^{2w}]
\end{array}
\end{equation}
For the first, start with the sphere of \cref{ex:45}, choosing
the two points of local degree one, one in each of the last two
fibres. For the second, start with \((14),(123)\) and the inverse
of their product in degree four, giving
\([2,1,1],[3,1],[4]\). Precompose with the double cover ramified
over the two ones of the first row. This gives
\([2^4],[3^2,1,1],[4^2]\). Choose the two ones in its second row.
In either case precompose with the degree-\(w\) power map after
moving the chosen points to zero and infinity. They each give
one point of local degree \(w\) and every other point gives \(w\)
copies. The two marks contribute one, so \cref{thm:lift} applies.
\end{proof}

\subsection{Three exceptions at orders three and five}

In the next construction it is essential that all three exceptional
points may be marked. In particular, the row supplying threes can
consist entirely of multiples of three, and the row supplying fives
entirely of multiples of five.

\begin{lemma}\label{lem:five}
For every even integer \(t>0\) prime to \(15\) there is a connected
sphere with marked rows
\begin{equation}\label{eq:five}
 [2^{t/2}],\qquad
 [\mk y,3^{(t-y)/3}],\qquad
 [\mk z,\mk w,5^{(t-z-w)/5}]
\end{equation}
for suitable positive integers \(y,z,w\).
Consequently if \(t\) is a gap, \(A,B,C\) cannot simultaneously
supply two, three and five at \(t\), respectively.
\end{lemma}
\begin{proof}
We use the complex case of \cite[Theorem~13.1(ii)]{TC}.
For \(5\nmid j\) put
\(\epsilon_j=\operatorname{sgn}\cos(\pi j/5)\).
The cited result gives the sphere with ordinary lengths \(2,3,5\)
and exceptional lists \(\varnothing,[y],[z,w]\) if
\begin{equation}\label{eq:rotation}
 3\nmid y,\qquad 5\nmid zw,\qquad
 \epsilon_z\epsilon_w=(-1)^y,\qquad
                 t=10y+6z+6w-30 .
\end{equation}
Write \(t=t_0+60k\), \(1\le t_0\le60\), \(k\ge0\).
Take \(w=w_0+10k\) and use the following values.
\begin{equation}\label{eq:residues}
\begin{array}{c|c@{\quad}c|c@{\quad}c|c@{\quad}c|c}
 t_0&(y,z,w_0)&t_0&(y,z,w_0)&t_0&(y,z,w_0)&t_0&(y,z,w_0)\\ \hline
 2&(2,1,1)&16&(1,2,4)&32&(2,3,4)&46&(1,3,8)\\
 4&(1,1,3)&22&(1,1,6)&34&(1,2,7)&52&(1,3,9)\\
 8&(2,1,2)&26&(2,3,3)&38&(2,4,4)&56&(2,2,9)\\
 14&(2,2,2)&28&(1,1,7)&44&(2,1,8)&58&(1,4,9)
\end{array}
\end{equation}
The positive signs occur at \(j\equiv\pm1,\pm2\bmod10\).
Using these four residues checks the sign condition in every entry.
For instance, at \(16\) the exceptions are \(1,2,4\), with opposite
signs at \(2,4\), and \(10+12+24-30=16\).
For every entry \(t_0-y\) and \(t_0-z-w_0\) are nonnegative
multiples of three and five, respectively. Increasing \(k\) by
one adds \(20\) ordinary threes and \(10\) ordinary fives,
preserving \eqref{eq:rotation}. The list covers all the permitted
residues. The sphere has three marks, of contribution two.
Only ordinary parts are required from the original rows, in
quantities at most \(\fl{t/j}\) for ordinary length \(j\).
This proves the last assertion by \cref{thm:lift}.
\end{proof}

\subsection{Two small degrees}

\begin{lemma}\label{lem:14}
Suppose \(h=14\) or \(16\) is a gap. If \(A\) supplies two and
\(B\) supplies three at \(h\), then row \(C\) has no part in
\(\{3,4,5,6\}\).
\end{lemma}
\begin{proof}
If \(c\) is such a part, consider the following rows in degree \(h\).
\begin{equation}\label{eq:little}
 [2^{h/2}],\qquad
 [3^{\fl{h/3}},\mk{h\bmod3}],\qquad [c,\mk{h-c}].
\end{equation}
Let \(S\) consist of consecutive three-cycles starting at \(1\),
with the remaining letters in one cycle in increasing order.
For \(R\) take the product of disjoint transpositions in the
corresponding line of \eqref{eq:pairs}.
\begin{equation}\label{eq:pairs}
\begin{array}{cc|l}
 h&c&\multicolumn{1}{c}{R}\\ \hline
14&3&(1\,6)(2\,8)(3\,9)(4\,11)(5\,14)(7\,12)(10\,13)\\
14&4&(1\,9)(2\,6)(3\,10)(4\,13)(5\,12)(7\,11)(8\,14)\\
14&5&(1\,9)(2\,5)(3\,12)(4\,7)(6\,10)(8\,13)(11\,14)\\
14&6&(1\,10)(2\,6)(3\,4)(5\,14)(7\,11)(8\,12)(9\,13)\\
16&3&(1\,13)(2\,6)(3\,9)(4\,8)(5\,12)(7\,10)(11\,15)(14\,16)\\
16&4&(1\,9)(2\,15)(3\,13)(4\,12)(5\,7)(6\,11)(8\,14)(10\,16)\\
16&5&(1\,15)(2\,9)(3\,11)(4\,14)(5\,10)(6\,13)(7\,12)(8\,16)\\
16&6&(1\,6)(2\,11)(3\,5)(4\,14)(7\,12)(8\,10)(9\,13)(15\,16)
\end{array}
\end{equation}
In each case \(RS\) has two cycles of lengths \(c,h-c\) and
the orbit of \(1\) under \(R,S\) is the whole set.
Taking \((RS)^{-1}\) gives \eqref{eq:little}. The length sum is
\(h/2+\fl{h/3}+1+2=h\). Thus the auxiliary surface is a torus
with two marks, and \cref{thm:lift} gives the contradiction.
\end{proof}

\section{Odd composite degrees}\label{sec:odd}

Let \(d\) be odd and composite. Let \(h\) be its least gap, which
exists by \cref{lem:window} and the finite calculation in
\cref{sec:oddcheck}. By \cref{cor:supply}, \(h\ge4\).
Unless we specify another gap, \(H_i,F_i,B_i\) refer to \(h\).
We adapt the estimates of \cite[\S\S18--19]{TC}. The main point is
to choose the first two rows once, leaving a choice of four covers
according to the parts in the last row.

\subsection{Deleting initial parts}

\begin{lemma}\label{lem:tail}
Put \(b_i=B_i(h)\) and \(D=d-h-1\). From row \(i\) delete its
first \(b_i\) parts, or all its parts if there are fewer.
The remaining list has weight at most \(D\) and every remaining
part is at least \(\fl{h/b_i}+1\).
If \(b_1\le b_2\le b_3\) and the remaining lengths are \(L_i\), then
\begin{equation}\label{eq:tail}
                 d-2\le h+b_1+\sum_i L_i .
\end{equation}
\end{lemma}
\begin{proof}
If any parts remain, we have deleted weight at least \(h\), as
\(b_i\ge H_i\). Equality would give \(F_i\ge b_i\), contradicting
\(b_i\ge F_i+2\). The last deleted part is therefore strictly
greater than \(h/b_i\), and all remaining parts are at least as
large. Finally \(\ell_i\le b_i+L_i\), and by \eqref{eq:two}
we have \(b_2+b_3+2a\le h\). Use \(\sum_i\ell_i=d-2-2a\).
\end{proof}

\begin{lemma}\label{lem:four}
If \(d\ge1001\), then \(h\ne4\).
\end{lemma}
\begin{proof}
At \(h=4\) we have \(a\le1\) and \(b_i\le3\) by \eqref{eq:two}.
If one \(b_i\) is three, the other two are one. By \cref{lem:tail}
the total length is at most
\[
                   5+(d-5)(1/2+2/5).
\]
If all \(b_i\le2\), every remaining part is at least three.
By \cref{lem:threes} some row has no three. This row also has no
four, since a four gives \(F_i\ge1\) and \(b_i\ge3\). Hence in this
case the total length is at most
\[
                   6+(d-5)(2/3+1/5).
\]
Both bounds are less than \(d-4\le d-2-2a\).
\end{proof}

\subsection{Four choices of the gap}

Assume for now that \(d\ge1001\), so \(h\ge6\) by \cref{lem:four}.
Let \(q,b,t\) be the least gaps subject, respectively, to
\(4\mid q\), \(8\mid b\), \(\gcd(t,15)=1\).
In particular \(h\le q\le b\). Set
\begin{equation}\label{eq:MT}
 M=\max\{b,t\},\qquad n=h/2-1,\qquad
 T=\max\{\ce{h/3},b/4,\fl{t/3}\}.
\end{equation}

\begin{lemma}\label{lem:slack}
The gaps \(q,b,t\) exist. With the notation of \eqref{eq:MT},
the following three bounds hold.
\begin{align}
 d&>30h+3M ,\label{eq:n1}\\
 d&>10h+31n+13(T-1)+4(\fl{h/4}-1) ,\label{eq:n2}\\
 d&>7(h+3)+36n+24(q/4-1)+18(b/4-1)\notag\\
   &\hspace{26mm}{}+12(\fl{t/5}-1)+6(\fl{h/6}-1) .\label{eq:n3}
\end{align}
\end{lemma}
\begin{proof}
For \(d<10^6\) see \cref{sec:sieve}. For \(d\ge10^6\),
\cref{lem:window} gives \(h,q,b,t<d/50\).
With \(x=d/50\) we have \(n<x/2\) and \(T-1<x/3\).
The right hand sides are less than \(33x\), \((185/6)x\)
and \((389/10)x\), respectively. In the last bound we have used
\(7\cdot3-36<0\). Each coefficient is less than \(50\).
\end{proof}

\subsection{Two rows with many small parts}

For any positive integer \(j\) we have the estimate
\begin{equation}\label{eq:count}
 \ell_i=\frac dj+\sum_{v\in \lambda_i}(1-v/j)
      \le\frac dj+\sum_{1\le v<j}(1-v/j)\lambda_i(v).
\end{equation}
We use this successively with different values of \(j\) in the
three rows.

\begin{lemma}\label{lem:A}
There is a row \(A\) with at least \(M/2\) twos.
For each of the other two rows \(i\) we have
\begin{equation}\label{eq:other}
               B_i\le h/2-2G,\qquad u_i+m_i\le n-2G .
\end{equation}
\end{lemma}
\begin{proof}
Two rows with at least \(h/2\) twos would each have \(B_i\ge h/2+2\),
contrary to \eqref{eq:two}. Suppose that all rows have fewer than
\(M/2\) twos. Put \(X_i=2u_i+m_i\) and
\(Y_i=\sum_{v\in \lambda_i,\ v>3}(v-3)\). Since two rows have fewer
than \(h/2\) twos and \(u_i\le h-2G\), we have
\[
 \sum_i X_i<7h+M/2-12G,\qquad
 \sum_i Y_i=\sum_i X_i+6G .
\]
The equality follows by summing \(Y_i-X_i=d-3\ell_i\).
For \(v>3\), \(v\le4(v-3)\). In each row the parts different from
three therefore have weight at most
\[
 u_i+2m_i+4Y_i
       <h+M+4(7h+M/2)=29h+3M<d-h
\]
by \eqref{eq:n1}. All rows supply three at \(h\), contradicting
\cref{lem:threes}.

Fix a row \(A\) with \(m_A\ge M/2\). It has an exact selection of
\(h/2\) twos. By \eqref{eq:two} each other \(B_i\) is at most
\(h-2a-(h/2+2)=h/2-2G\). If that row had at least \(h/2-2G\)
ones and twos together, its first \(h/2-2G\) parts would have
weight less than \(h\), contradicting this bound on \(H_i\).
\end{proof}

\begin{lemma}\label{lem:B}
One of the rows other than \(A\) has at least \(T\) threes.
\end{lemma}
\begin{proof}
Otherwise each of the other two rows has at most \(T-1\) threes.
By \cref{lem:tori} at least one of them has at most
\(\fl{h/4}-1\) fours, since \(A\) supplies two at \(h\).
Use \eqref{eq:count} with \(j=5\) in this row, \(j=4\) in the
other and \(j=2\) in \(A\). The coefficients for ones and twos
are at most \(4/5\) and \(3/4\) in the first two estimates,
respectively. For threes the coefficients are \(2/5\) and \(1/4\).
Adding and using \eqref{eq:other} gives
\[
 \frac d{20}\le 2G+\frac{u_A}{2}
      +\frac{31}{20}(n-2G)+\frac{13}{20}(T-1)
      +\frac15(\fl{h/4}-1).
\]
Here \(1/20=1-1/2-1/4-1/5\). Since \(u_A\le h-2G\), the terms
in \(G\) have negative total coefficient after substitution.
Multiplying by \(20\) contradicts \eqref{eq:n2}.
\end{proof}

\subsection{The third row}

\begin{proposition}\label{prop:largeodd}
There is no counterexample of odd degree \(d\ge1001\).
\end{proposition}
\begin{proof}
Keep \(A\) as in \cref{lem:A}, choose \(B\) as in \cref{lem:B},
and denote the remaining row by \(C\). The next table gives
sufficient multiplicities for four applications of \cref{thm:lift}.
In the column for \(C\) we specify the size as well as the number
of parts needed.
\begin{equation}\label{eq:C}
\begin{array}{c|cc|c|l}
 \text{gap}& A(2)&B(3)& C &\text{construction}\\ \hline
 q&q/2&q/4& C(3)\ge q/4&\text{\cref{lem:axes}, \eqref{eq:axes}}\\
 b&b/2&b/4& C(4)\ge b/4&\text{\cref{lem:axes}, \eqref{eq:axes}}\\
 t&t/2&\fl{t/3}& C(5)\ge \fl{t/5}&\text{\cref{lem:five}, \eqref{eq:five}}\\
 h&h/2&\fl{h/3}& C(6)\ge \fl{h/6}&\text{\cref{lem:tori}, \eqref{eq:tori}}
\end{array}
\end{equation}
Since \(q\le b\), the first two multiplicities in each line of \eqref{eq:C} are
at most \(M/2\) and \(T\), respectively. We need only one of
the four covers. Since none of the entries in the column for \(C\)
can hold, \(C(j)\le c_j\) for \(3\le j\le6\), where
\[
 c_3=q/4-1,\quad c_4=b/4-1,\quad
 c_5=\fl{t/5}-1,\quad c_6=\fl{h/6}-1 .
\]

We use \eqref{eq:two} once more to relate the small parts of
\(A\) to those of \(B\). Take the largest even number of ones
available in \(A\) and fill to weight \(h\) with twos.
This is possible because \(u_A\le h-2G\) and \(m_A\ge h/2\).
We get
\[
                 F_A\ge h/2+(u_A-1)/2 .
\]
In \(B\) all the ones and twos together weigh less than \(h\)
by \eqref{eq:other}. There are at least \(\ce{h/3}\) threes, so
the first \(H_B\) parts end in a three. Their weight is
\(3H_B-X_B\), where \(X_B=2u_B+m_B\). Hence
\[
 \frac h2+\frac{u_A-1}{2}+\frac{h+X_B}{3}
       \le F_A+H_B\le h-2G .
\]
Equivalently,
\begin{equation}\label{eq:AB}
                2G+u_A/2+X_B/3\le (h+3)/6 .
\end{equation}

Apply \eqref{eq:count} with \(j=2,3,7\) to \(A,B,C\) in that
order. For \(C\) we have \(u_C+m_C\le n\) by \eqref{eq:other}.
Since \(1-1/2-1/3-1/7=1/42\), we obtain
\[
 \frac d{42}\le 2G+\frac{u_A}{2}+\frac{X_B}{3}
                  +\frac{6n+4c_3+3c_4+2c_5+c_6}{7}.
\]
Using \eqref{eq:AB} and multiplying by \(42\) contradicts
\eqref{eq:n3}.
\end{proof}

\subsection{Odd degrees below one thousand}

For \(9\le d<1000\) odd and composite, the least gap \(h\) is
at most \(18\) by \cref{sec:oddcheck}. We have excluded \(h=2\).
For \(4\le h\le18\), retain from each row just the integer
\(b_i=B_i(h)\) and the set
\[
 S_i=\{j\in\{2,3,4\}: \lambda_i(j)\ge\fl{h/j}\}.
\]
Order the rows so that \(b_1\le b_2\le b_3\).
We describe the restrictions on these data.

\begin{lemma}\label{lem:patterns}
In a counterexample the following conditions hold.
\begin{enumerate}
\item We have \(1\le b_1\le b_2\le b_3<h\), \(b_2+b_3\le h\),
and \(b_i\ge\fl{h/j}+1+\ind_{j\mid h}\) for \(j\in S_i\).
\item At least one \(S_i\) omits three. Only \(S_3\) can contain two.
If it does, at least one of \(S_1,S_2\) omits four.
\item Suppose \(2\in S_3\) and \(3\in S_i\) for \(i=1\) or \(2\).
Then \(h\) is \(14\) or \(16\). For \(k\in\{1,2\}\setminus\{i\}\)
we have \(S_k=\varnothing\), and all parts remaining in row \(k\)
after the deletion of \cref{lem:tail} are at least seven.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (i) follows from \eqref{eq:two} and \eqref{eq:supply}. A row supplying
two has \(b_i\ge h/2+2\), so it must be last. Now
\cref{lem:threes,lem:tori} give (ii). In (iii) we must have
\[
        h/2+2+\fl{h/3}+1+\ind_{3\mid h}\le h .
\]
Of \(4,6,\ldots,18\) only \(14,16\) satisfy this inequality.
By \cref{lem:14}, row \(k\) has no three, four, five or six.
It cannot supply two, and since \(b_k<h/2\) its remaining parts
are strictly greater than two. This proves (iii).
\end{proof}

\begin{proposition}\label{prop:smallodd}
There is no counterexample of odd degree below \(1000\).
\end{proposition}
\begin{proof}
For a row in \cref{lem:patterns}(iii) with index \(k\), bound its
remaining length by \(U_k=\fl{D/7}\), where \(D=d-h-1\).
In any other row \(i\), form the nondecreasing list of integers
starting at \(\fl{h/b_i}+1\) in which \(j\in\{2,3,4\}\setminus S_i\)
occurs at most \(\fl{h/j}-1\) times. Use every allowed copy of a
restricted size, and repeat the first unrestricted size indefinitely.
Let \(U_i\) be the largest number of initial terms of this list
of sum at most \(D\). Among all lists of a fixed length satisfying
these restrictions the initial terms have least possible sum,
by comparison term by term. Thus \(L_i\le U_i\) by \cref{lem:tail}.

The finite enumeration in \cref{sec:oddcheck} gives
\[
                       h+b_1+U_1+U_2+U_3<d-2
\]
for every choice allowed by \cref{lem:patterns}. This contradicts
\eqref{eq:tail}.
\end{proof}

\section{Completion of the proof}\label{sec:conclude}

\begin{proof}[Proof of \cref{thm:main}]
Suppose that a compatible triple of genus \(g\ge2\) fails to be
realizable. Its degree is at least five and cannot be prime by
\cref{thm:zieve}. In genus two, \cref{prop:boundary} excludes
\(\sum_i1/\min \lambda_i\le1\). Thus all the restrictions in
\cref{sec:prefix} apply. For even degree they contradict
\cref{prop:smalleven,prop:largeeven}, and for odd degree they
contradict \cref{prop:smallodd,prop:largeodd}. In every application
of \cref{thm:lift} the resulting cover has the prescribed degree
\(p+s=d\). Restoring the order of the three rows as in
\cref{sec:intro} gives \eqref{eq:triple} and hence the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:full}]
For each \(d\), \cref{thm:main} supplies the three-branch case
required by \cref{prop:reduction}. Thus every compatible datum of
genus at least two outside \(E_1,E_2,E_3\) is realizable, while
\cref{prop:exceptions} excludes those three families. By \eqref{eq:RH}
this is exactly the asserted criterion.
\end{proof}

\appendix
\crefalias{section}{appendix}
\section{Finite verifications}\label{sec:verify}

We give the ranges and tests for the finite arguments.
The ancillary files use the Python standard library only
(version \(3.9\) or later). From the directory containing
\texttt{main.tex} the following commands carry out the checks.
\begin{verbatim}
python3 -I -B anc/genus2.py
python3 -I -B anc/check.py
python3 -I -B anc/crosscheck.py
python3 -I -B anc/exceptions.py
\end{verbatim}
All comparisons involving floors, ceilings or primality use integers.
The first program checks certificates, the second checks the numerical
bounds and the tables of covers, and the third gives a second
calculation of the counts and inequalities. The fourth checks
the obstruction in degree sixteen.

\subsection{The genus-two pieces}\label{sec:blocks}

Each line of \texttt{anc/g2.jsonl} is a JSON array
\[
                   [Q,[D_1,D_2,D_3],l,r,f,j] .
\]
Here \(Q\) is the ordered triple of rows, each listed increasingly,
of some common weight \(N\). Each \(D_i\) is an image list indexed
by \(0,\ldots,N\). The distinguished left and right triangles are
positive \(l\) and negative \(r\), respectively. The final two
fields identify the file and line of the certificate in \cite{RS}
from which the piece was obtained. All checks use the first four
fields alone.

The program \texttt{genus2.py} enumerates the rows as in
\cref{lem:pieces}. In the recursion for a partition of \(E\)
with at most \(k\) parts and lower bound \(a\), choose the first
part \(u\) between \(a\) and \(E\), then recurse with
\((E-u,k-1,u)\). Start with \(a=1\), return the empty list
when \(E=0\), and return no list if \(k=0<E\).
The set of required triples together with the periods is compared
for equality with the set of keys \(Q\) in the file. No key repeats.

For each key check that the \(D_i\) are bijections. At colour \(i\)
join positive \(x\) to negative \(D_j(x)\) for both \(j\ne i\).
In each connected component of this graph count the positive
triangles. These counts give the vertex degrees. Check that \(l,r\)
belong to different components, of the two specified degrees,
and compare the remaining counts as a multiset with the remaining
parts of that row. Independently compute \eqref{eq:D}, check the
product on every letter, compare the cycle lengths with the counts
and traverse the orbit of zero under the three permutations.
This checks \cref{def:piece}.

As a further check we close each residual piece with zero, one and
two copies of its period. In colour \(i\) a positive triangle
previously paired to the removed negative \(r\) is now paired to
\(D_i(l')\), where \(l'\) is the removed positive triangle in
the next piece and \(D_i\) here belongs to that piece.
This gives \(3(83+172+382)=1911\) triples. Their cycle lengths,
products and transitivity are checked directly. For an arbitrary
number of copies the assertion follows from \cref{lem:glue}.

For a second count let \(a_m(D,l)\) be the coefficient of \(x^D y^l\)
in \(\prod_{v=m}^{84}(1-yx^v)^{-1}\). Put
\[
 N_m(D)=\sum_{l_1+l_2+l_3=D-2}\prod_{i=1}^3 a_{m_i}(D,l_i)
\]
for the triple \(m=(m_1,m_2,m_3)\), taking \(N_m(D)=0\) for
\(D<5\). Adding one period is a bijection from triples counted at
\(D-L\) onto the triples at \(D\) admitting a removal.
The program \texttt{crosscheck.py} computes the coefficients by
successive multiplication and checks \(N_m(D)-N_m(D-L)\)
against the keys for each \(m\) and each \(5\le D\le84\).

\subsection{Prime differences}\label{sec:sieve}

The sieve in \texttt{check.py} starts with the integers from two
through \(10^6-1\). For each surviving \(i\le999\) cross out the
multiples of \(i\) starting at \(i^2\). Every composite in the
interval has a prime factor at most \(999\), so exactly the primes
survive. A search for a gap runs over positive integers \(s\) with
\(2s<d\), in increasing order, requiring \(d-s\ge5\) to survive.
For a gap with extra conditions, test the conditions before accepting
the first such \(s\).

For \(1000\le d<10^6\) the numbers of even and odd composite degrees
are \(499500\) and \(421170\), respectively. For each composite
degree the least gap satisfies \(40h\le d\). For every even degree
the search with \eqref{eq:gap} succeeds. For each odd composite
degree with \(h\ge6\) the searches for \(q,b,t\) succeed, and we
obtain the following minima of \(d\) minus the respective right hand
sides.
\[
\begin{array}{c|rrr}
 &\eqref{eq:n1}&\eqref{eq:n2}&\eqref{eq:n3}\\ \hline
 \text{minimum difference}&289&416&100\\
 \text{first degree attaining it}&1357&1359&1357
\end{array}
\]
The second calculation uses a linear sieve, recording the most recent
prime in each class modulo eight and fifteen as \(d\) increases.
For example, to find \(t\) subtract from \(d\) the largest of the
recorded primes in classes \(j\) with \(\gcd(j-d,15)=1\).
For the longer even-degree gap the second calculation tests primes
in increasing order starting just above \(d/2\).

\subsection{Small even degrees}\label{sec:evencheck}

For the \(497\) even degrees in \([6,1000)\) search for the first
gap \(s\) equal to one or to a prime. The gap is one in \(166\)
degrees, and the largest gap chosen is \(47\). Whenever \(s>1\),
check \(d>2t\) with \(t=s+1\) and put \(D=d-t\).
To verify \cref{lem:evencheck} run over
\[
  1\le x\le\fl{t/3},\qquad x\le y\le\fl{(t-x)/2},
                  \qquad H=(x,y,t-x-y).
\]
These are all the triples of positive lengths of sum \(t\) up to
permutation. For each \(j\) with \(H_j\ge2\) compute \eqref{eq:lowerlast},
including the replacement when \(s=3\), and test
\(\sum_i\fl{D/w_i}<D-2\). The \(5348\) tests count each eligible
position even when some lengths coincide.

The second program for these inequalities maximizes the total
length bound by dynamic programming. Put the distinguished position
first. Start with total prefix length zero and bound zero. For each
position with indicator \(\epsilon\) of being distinguished, try
each prefix length \(z\ge1+\epsilon\) keeping the new total at most
\(t\). Add \(z+\fl{D/w}\) to the bound, with
\(w=\ce{(t+\epsilon)/z}\) adjusted when \(s=3\).
Keep the largest bound for each new total. After three positions
the bound for total \(t\) must be less than \(d-2\).

\subsection{Small odd degrees}\label{sec:oddcheck}

There are \(332\) odd composite degrees in \([9,1000)\).
Their least gaps and the numbers of tests, summed over the degrees
with a fixed gap, are as follows.
\[
\begin{array}{c|rrrrrrrrr}
 h&2&4&6&8&10&12&14&16&18\\ \hline
 \text{degrees}&132&91&47&32&16&9&2&2&1\\
 \text{tests}&0&1183&3149&5760&9440&4140&3534&3734&2550
\end{array}
\]
The zero in the first column follows from \cref{cor:supply}.
For each of the other degrees make a list of pairs \((b,S)\)
by taking \(1\le b<h\) and all eight subsets of \(\{2,3,4\}\)
satisfying the individual lower bounds in \cref{lem:patterns}(i).
Order by \(b\), breaking ties by the binary code of \(S\).
Take nondecreasing triples from the list, allowing repetitions.
Discard triples violating the remaining conditions of
\cref{lem:patterns}. This ordering loses no possibility since the
rows may be permuted, including rows with equal \(b\).

For each surviving triple carry out one test of the strict inequality
in the proof of \cref{prop:smallodd}. To compute a row bound begin
with weight \(D\) available and length zero. For successive restricted
sizes \(j\), beginning at \(\fl{h/b}+1\), add
\(\min\{\fl{h/j}-1,\fl{W/j}\}\) parts of size \(j\) and deduct their
weight from the current allowance \(W\). At the first unrestricted
size \(j\) add \(\fl{W/j}\) and stop. Use \(\fl{D/7}\) instead
in the special row of \cref{lem:patterns}(iii).

For comparison, the second calculation orders only the \(b_i\)
and takes all ordered choices of the three sets. For a remaining
list of length \(L\) with lower bound \(z=\fl{h/b}+1\), it uses
\[
               rL\le D+\sum_{j=z}^{r-1}(r-j)(\fl{h/j}-1)
\]
for each \(r\) from \(z\) up to and including the first unrestricted
size. This follows by bounding the total shortfall from \(r\)
among parts less than \(r\). It takes the best of these upper
bounds, with the same special rule at seven, and tests
\(\sum_i (b_i+U_i)<d-2-2\fl{(h-b_2-b_3)/2}\)
using its resulting bounds \(U_i\).

\subsection{The two tables of covers}\label{sec:tablechecks}

The program \texttt{check.py} reads the entries of
\eqref{eq:residues} and \eqref{eq:pairs} from \texttt{sections/systems.tex}.
For \eqref{eq:residues} it compares the first coordinates with all
positive even integers up to sixty prime to fifteen, checks
\eqref{eq:rotation} and checks the ordinary multiplicities and
length sum. For \eqref{eq:pairs} it verifies that each first
permutation is a product of disjoint transpositions using every
letter, constructs the second permutation in \cref{lem:14}, computes
the cycles of the product and traverses the orbit of one.

\subsection{The exceptional datum of degree sixteen}\label{sec:check16}

For \(E_2\) in \cref{prop:exceptions}, label the sheets from zero
to fifteen and take
\[
  \pi=(1\,2\,3)(4\,5\,6)(7\,8\,9)(10\,11\,12)(13\,14\,15).
\]
Set \(\tau(0)=1\) and \(\tau(1)=0\). On the remaining letters
choose the smallest unused letter \(x\) and, for each unused
\(y\ne x\), set \(\tau(x)=y\) and \(\tau(y)=x\) and recurse on
the remaining set. The partner of \(x\) determines the branch
uniquely, so each matching occurs exactly once. At each leaf,
trace the cycles of \(x\mapsto\pi(\tau(x))\) and count how many
have each length from one to sixteen. The program
\texttt{exceptions.py} visits \(13\cdot11\cdots3\cdot1=135135\)
leaves. At every leaf some count is odd.

\Needspace{20\baselineskip}
\bibliographystyle{amsalpha}
\bibliography{references}
\end{document}